\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\argmax}{\operatorname*{arg\,max}}
\newcommand{\argmin}{\operatorname*{arg\,min}}
\title{Coexistence and Regularity of Optimal Allocation\\in Resonant Harmonic Prediction}
\author{Atsuo Sadahiro}
\date{13 December 2026\\\small EULER-P2 --- v1.0.0-RC2}
\begin{document}
\maketitle
\begin{abstract}
We study the perturbation of high-order worst-phase contacts in repeated initial-coordinate sensing of harmonic systems. For a fixed contact order $2r$, we derive a multi-parameter high-budget limit for Gaussian posterior variance and deterministic aggregate ellipsoidal error. A convex allocation problem with a tilted polynomial describes the next risk coefficient and auxiliary count. We give exact coexistence intervals for the worst rescaled phase locations, sharp degree bounds on the number of contacts and intervals, and an endpoint regularity theorem: an even contact multiplicity $m$ yields a fractional tangent remainder of order $m/(m-1)$ before optimization but an integer-order mismatch $m$ after allocation optimization. We also identify the entire subdifferential in the scaled perturbation vector as a finite moment polytope. Although the partial derivative in the first coefficient is always unique, three or more active locations with an interior balance produce nondifferentiability in the quadratic perturbation. We prove Lipschitz stability of the optimal multiplier, derive a complete Hadamard directional response by a scalar projection rule even at polygonal corners, and classify joint differentiability of the allocation. The latter can fail at an extreme balance where the value is differentiable. An explicit cubic unfolding at such a balance exhibits a nonzero jump in the second derivative of the value. We establish compact-uniform quantitative error and near-optimal allocation bounds and a sharper two-term integer count expansion for the three-mode Gaussian case. The fixed-support crossover proof is self-contained; its extension to global coordinate selection uses the companion support-gap theorem. All transition statements concern the rescaled limiting coefficient, not exact finite-budget phase ties or derivative convergence.
\end{abstract}

\noindent\textbf{Status.} Primarily AI-generated mathematical manuscript prepared for contributor review and possible deposit. No independent external peer review, formal verification, or priority certification. Contributor confirmation and authorization are required before deposit.
\section{Problem and relation to the companion study}
A harmonic readout at time $\tau$ is $b(\tau)^T X$, with two coordinates per mode and coefficients $(\cos(\omega_j\tau+\phi_j),\sin(\omega_j\tau+\phi_j))$ for unit weights. Repetitions measure the same initial coordinates, not subsequent states. Counts $n_i$ are nonnegative integers with sum at most $B$. Their positive support is fixed before the horizon or data are known. The estimator may use the horizon. We compare a fixed support with global selection subject to a cardinality budget. In the Gaussian convention (G), $X$ has standard Gaussian prior and independent observation errors have unit variance. In the deterministic convention (D), $\|X\|\le1$ and the complete whitened vector of observation errors has norm at most one. This is one aggregate constraint, not independent bounded errors per shot.

The companion manuscript \cite{P1} studies forbidden and realizable allocation exponents and the discrete trigonometric rigidity of the optimal support. Here the question is different: how do optimal allocations and the highest-risk phase locations change when the high-order contact is unfolded? The physical family in Section~\ref{sec:physical} is shared, but the multivariate crossover, sharp contact counts, coexistence intervals and regularity classification are the main subject of this paper. Classical two-ellipsoid optimal recovery \cite{FL} and convex max-function calculus \cite{Bertsekas} supply background, not novelty claims. Multiple global maximizers are related to Maxwell sets in the terminology of singularity theory (for a contextual example, see \cite{SK}); our use of ``coexistence'' refers to worst-phase locations in a variational limit, not thermodynamic phases.

Write $p_i=b_i^2$ and $U=\sum_{i\notin S}p_i$ for the omitted mass. For fixed support $S$ the squared risks at a phase are
\begin{align}
 V(p,n)&=U+\sum_{i\in S}\frac{p_i}{1+n_i},\label{eq:G}\\
 R(p,n)&=\min_{0\le u\le1}\left(\frac{U}{1-u}+\sum_{i\in S}\frac{p_i}{1-u+u n_i}\right).\label{eq:D}
\end{align}
Use endpoint limits with zero numerators omitted. We minimize the maximum over the compact squared-phase orbit. The first formula follows from Gaussian conditioning. For completeness, the second follows from the next scalar fact.
\begin{lemma}[Scalar recovery]
For $Y=LX+e$, $\|X\|,\|e\|\le1$, the squared minimax error for $b^TX$ is $\min_{0\le u\le1}b^T[(1-u)I+uL^TL]^{-1}b$ (endpoint limits).
\end{lemma}
\begin{proof}
For $0<u<1$, complete the square in $(1-u)\|X\|^2+u\|Y-LX\|^2\le1$. The feasible set lies in an ellipsoid of squared radius at most one in the metric $G_u=(1-u)I+uL^TL$. Its scalar midpoint gives the indicated upper bound. Conversely zero data permit both signs of any $X$ satisfying $\|X\|,\|LX\|\le1$. At an interior minimizer of $q(u)=b^TG_u^{-1}b>0$, the choice $X=G_u^{-1}b/\sqrt q$ has $X^TG_u X=1$ and, by $q'=0$, $\|LX\|=\|X\|=1$. It attains the lower bound. At the left endpoint the derivative sign gives $\|LX\|\le\|X\|=1$ for the analogous vector. At the right endpoint, if finite, $b$ is in the range of $L^TL$ and the inverse on that range together with the left derivative gives $\|X\|\le\|LX\|=1$. The zero target is trivial. Repetitions yield $L^TL=\operatorname{diag}(n_i)$, giving \eqref{eq:D}.
\end{proof}
\section{Harmonic unfolding and the high-budget limit}\label{sec:physical}
Fix $r\ge2$. Take $N=2r-1$ unit-weight modes, frequencies $(1,2,2,\ldots,r,r)\omega_0$, and phases $(0,\phi_2,-\phi_2,\ldots,\phi_r,-\phi_r)$. Our reference support $S$ measures all momentum coordinates. Put $z=\sin^2(\omega_0\tau)$ and $c_j=\cos(2\phi_j)$. The omitted mass and the sum of observed masses in the pair of frequency $j\omega_0$ are
\[
 U(z)=1-z+\sum_{j=2}^r[1+c_j T_j(1-2z)],\qquad H_j(z)=1-c_jT_j(1-2z),
\]
where $T_j$ is the Chebyshev polynomial. The low observed mass is $z$; the two high masses of pair $j$ equal $h_j=(1-c_j)/2$ at $z=0$. At other phases their individual values can differ; the sum formula suffices for equal-pair upper constructions. Reflection about zero exchanges the high masses. The phase orbit covers $z\in[0,1]$ with both signs of the underlying phase.

Let $L_r=\binom{2r}{r-1}$ and set
\[
 c_j^0=\frac{(-1)^{j+1}}{2L_r}\binom{2r}{r-j},\qquad
 F=\frac{2r-1}{2}+\frac{r+1}{4r},\qquad D=\frac{4^{r-1}}{L_r}.
\]
The binomial Fourier expansion of $\sin^{2r}\theta$ gives $U_0(z)=F-Dz^r$. All $|c_j^0|<1/2$.
\begin{lemma}[Local physical realization]\label{lem:embed}
For arbitrary sufficiently small real $d_1,\ldots,d_{r-1}$ there are unique $c_j$ near $c_j^0$ such that
\begin{equation} U_d(z)=F_d-D_d z^r+\sum_{\ell=1}^{r-1}d_\ell z^\ell.\label{eq:unfold}\end{equation}
Here $F_d\to F$, $D_d\to D$ as $d\to0$. All phases can be chosen real.
\end{lemma}
\begin{proof}
The constant and fundamental cosine coefficients of $z^\ell$ are $m_\ell=4^{-\ell}\binom{2\ell}{\ell}$ and $b_\ell=-2\,4^{-\ell}\binom{2\ell}{\ell-1}$ for $\ell\ge1$. Set $d_r=-\sum_{\ell<r}b_\ell d_\ell/b_r$ and $d_0=-\sum_{\ell=1}^r m_\ell d_\ell$. Then $\sum_{\ell=0}^r d_\ell z^\ell$ has zero constant and fundamental Fourier coefficients and is uniquely a sum of $T_j(1-2z)$ for $2\le j\le r$. Its coefficients are exactly $c_j-c_j^0$. This gives $F_d=F+d_0$, $D_d=D-d_r$. By continuity $D_d>0$, $|c_j|<1$ and $\phi_j=\tfrac12\arccos c_j$ is allowed.
\end{proof}

\subsection{Crossover theorem}
Define $C_d=(2\sum_{j=2}^r\sqrt{h_j})^2$, with limit $C>0$. Put $t=B^{-1}$ in G, $t=B^{-1/2}$ in D; $\delta=t^{1/(2r-1)}$. Use $v_d=1$ in G and $v_d=\sqrt{C_d/F_d}$ in D, with limit $v$. The baseline is $L_d=F_d+C_dt$ in G and $F_d+2\sqrt{F_dC_d}\,t$ in D. Do not replace $F_d$ by the critical $F$ in this baseline.
\begin{theorem}[Multi-parameter crossover]\label{thm:cross}
Assume $d_\ell=\delta^{2(r-\ell)}\kappa_{\ell,B}$, where $\kappa_{\ell,B}\to\kappa_\ell\in\R$ for $1\le\ell<r$. Set $Q(y)=-Dy^r+\sum_{\ell=1}^{r-1}\kappa_\ell y^\ell$ and
\begin{equation}
 \mathcal L(x)=\frac{Cx}{v}+\max_{y\ge0}\left(Q(y)+\frac{y}{vx}\right),\quad x>0.\label{eq:L}
\end{equation}
There is a unique minimizer $x_*>0$. For fixed support $S$, every exact integer optimum, and every design within $o(t\delta)$ of the optimum, has low count $n/(B\delta)\to x_*$, with optimal squared risk
\begin{equation} L_d+t\delta\mathcal L(x_*)+o(t\delta).\label{eq:riskexp}\end{equation}
High-coordinate proportions tend to $\sqrt{h_j^0}/(2\sum_{j=2}^r\sqrt{h_j^0})$, separately for each coordinate in pair $j$. The noiseless floor is $F_d+t\delta\max Q+o(t\delta)$.
\end{theorem}
\begin{proof}
All constants may depend on fixed $r$ and a bound on the scaled coefficients. Near zero all high masses are bounded below. Reflection and analyticity give $C_d(z)=(\sum_{i\text{ high}}\sqrt{p_i(z)})^2=C_d+O(z)$ there, locally uniformly. Let $H=2r-2$.

\emph{Upper estimate.} Fix $x>0$ and choose $n=xB\delta+O(1)$. Distribute the remainder equally within each high pair, with pair proportions proportional to $2\sqrt{h_j}$. Round down, leaving at most $H$ unused repetitions. At $z=0$ the high contribution is $C_d/(B-n)+O(B^{-2})$ in G, or $C_d/[u(B-n)]+O(t^2+t/B)$ in D at the feasible multiplier $u=v_dt$. The high contribution changes by $O(tz)$ uniformly on $[0,1]$ because the pair sums are polynomials with bounded derivatives. In D we evaluate this multiplier at every phase, not interchange the phase maximum and multiplier minimum. Its omitted contribution is $U_d+v_dt F_d+O(t^2+t|U_d-F_d|)$.

Set $z=\delta^2y$; then $\delta^{2r}=t\delta$. Subtract the baseline and divide by $t\delta$. On compact $y$ intervals the resulting upper expression converges to $Cx/v+Q(y)+y/(vx)$. On the whole rescaled interval $[0,\delta^{-2}]$, the omitted term is a polynomial with leading coefficient bounded strictly below zero, and all other normalized terms are bounded by a constant plus a constant times $y$ (the high variation is $O(\delta y)$). Thus maximizers of the upper expression lie in a fixed compact interval. This gives the claimed upper bound and, by polynomial localization without measured terms, the floor expansion.

\emph{Lower estimate and localization.} A near-optimal sequence has worst risk at most $L_d+O(t\delta)$. At $z=0$, Cauchy--Schwarz bounds its high term below by $C_d/(B-n+H)$ in G, yielding $n=O(B\delta)$. In D use the lower expression
\[
 \min_u\left[\frac{F_d}{1-u}+\frac{C_d}{u(B-n)+H(1-u)}\right].
\]
Its minimizing multiplier has $u=O(t)$ by the first term and $u(B-n)+H\ge\Omega(t^{-1})$ by the second term, so $u=\Theta(t)$ and $B-n=\Omega(B)$. Cauchy applied to denominators $(B-n-H)(1-u)$ and $u(B-n)+H(1-u)$ gives the lower bound
\[
 \frac{(\sqrt{(B-n-H)F_d}+\sqrt{C_d})^2}{B-n}
 \ge F_d+2\sqrt{F_dC_d/(B-n)}-O(B^{-1}).
\]
Comparison implies $n=O(B\delta)$ also in D. At $z=\delta^2$ the omitted and high terms alone are at least $L_d-O(t\delta)$ by the same inequalities using $U_d(z)$ and $C_d(z)$. In D the same multiplier bounds hold even with the low term retained. The low numerator $\delta^2$ forces $n=\Omega(B\delta)$ in each model. Thus $x=n/(B\delta)$ lies in a compact positive interval.

For bounded $y$, Cauchy on high coordinates and expansion give the lower expression $L_d+t\delta[Cx+Q(y)+y/x]+o(t\delta)$ in G. In D write the minimizing multiplier $u=h t$ (now $h$ stays in a compact positive interval); the lower expression is
\[
 F_d+t(F_d h+C_d/h)+t\delta[Cx/h+Q(y)+y/(h x)]+o(t\delta).
\]
The remainders are uniform in these compact ranges, since $t^2=o(t\delta)$ and $C_d(z)-C_d=O(\delta^2)$. The upper bound forces $h-v_d\to0$ by the strict minimum of $F_dh+C_d/h$. Drop the nonnegative excess at order $t$. Choose a maximizing $y$ of $Q(y)+y/(vx)$ before the multiplier minimization; such witnesses are in a common compact interval by polynomial coercivity. This proves the lower bound $\mathcal L(x)+o(1)$ after normalization. This argument does not require all available budget to be used, since replacing the high total by $B-n$ only weakens lower bounds.

Existence and uniqueness of the minimizer follow from Theorem~\ref{thm:dual} below. Compactness of $x$ and uniqueness force all near-optimal counts to converge. At $z=0$ equality in the leading Cauchy lower bound (and, in D, strict minimization in $h$) forces all high fractions to be proportional to $\sqrt{h_j^0}$ with sum one. Otherwise a subsequence incurs a strictly positive leading coefficient excess; a vanishing high fraction is excluded by the positive mass and upper bound. This completes the proof.
\end{proof}
\begin{corollary}[Global selection, conditional on the companion support gap]\label{cor:global}
Suppose the companion theorem \cite{P1} holds: at $d=0$, with ordinary support budget $N=2r-1$, precisely $S$ and its translated counterpart minimize the noiseless floor, separated by a positive gap from the other supports. Then Theorem~\ref{thm:cross} holds for global coordinate selection as well, including all exact integer optima.
\end{corollary}
\begin{proof}
The finite family of support floors is continuous in the phase offsets (maximum over a fixed compact circle), so the gap persists locally. Both reference supports remain equivalent under a time shift by $\pi/(2\omega_0)$ and interchange of coordinate types at odd frequencies. A balanced allocation has risk floor plus $O(t)$ uniformly in the neighborhood, whereas a competing support's risk is at least its separated floor. This proves the conclusion for sufficiently large $B$ and also for the near-optimal sequences of the theorem.
\end{proof}
\begin{remark}
The support-gap proof is not duplicated here; the fixed-support theorem and the entire subsequent polynomial theory are unconditional. The corollary is explicitly source-dependent until the companion result has independent scrutiny. The package pins both the E17 archived TeX and the local P1 RC1 submission source (theorem label \texttt{thm:physgap}); the theorem and proof agree. Submission is not independent verification.
\end{remark}

\subsection{Quantitative uniform crossover and near-optimal designs}\label{sec:quant}
The following refinement uses the actual scaled coefficients $\kappa_B$ at each budget, not a limiting vector substituted in a rate estimate. For readability write $\kappa=\kappa_B$, $Q_\kappa=-Dy^r+\sum_{\ell<r}\kappa_\ell y^\ell$, $K_\kappa=\min\mathcal L_\kappa$ and $x_\kappa=\argmin\mathcal L_\kappa$ as in \eqref{eq:L}. Set $H=2r-2$, $\rho_{d,i}=\sqrt{p_i(0)}/\sum_{j\text{ high}}\sqrt{p_j(0)}$. For a design write $x=n/(B\delta)$, $q_i=n_i/B$ for its high-coordinate fractions, $q_i^0=(1-\delta x)\rho_{d,i}$, and $\ell_0=1-\delta x-\sum_i q_i\ge0$ for the unused fraction. The quantities $F_d,D_d,C_d,v_d,L_d$ retain their physical dependence on $d$.
\begin{theorem}[Quantitative crossover]\label{thm:quant}
Fix $r$, a compact set of scaled coefficients $\kappa$, and $\eta_0\ge0$. Uniformly for sufficiently large integer $B$, the fixed-support optimum satisfies
\begin{equation} W_B^*=L_d+t\delta K_\kappa+O(t\delta^2).\label{eq:quantval}\end{equation}
Every design with $W_B\le W_B^*+\eta t\delta$, $0\le\eta\le\eta_0$, satisfies
\begin{align}
 |x-x_\kappa|&=O(\sqrt{\delta+\eta}),\label{eq:quantx}\\
 \|q-q^0\|_2&=O(\sqrt{\delta^2+\delta\eta}),\qquad
 \ell_0=O(\delta^2+\delta\eta).\label{eq:quantq}
\end{align}
In D, at a phase $z=\delta^2 y$ where $y$ maximizes $Q_\kappa(y)+y/(vx)$, any minimizing multiplier $u=ht$ obeys $|h-v_d|=O(\sqrt{\delta^2+\delta\eta})$. The floor is $F_d+t\delta\max Q_\kappa+O(t\delta^3)$. In particular $q-\rho_0=O(\delta)$ for exact optima, and the absolute low-count discrepancy from $B\delta x_\kappa$ is $O(B\delta^{3/2})$. These estimates are not asserted to be sharp in general.
\end{theorem}
\begin{proof}
The embedding of Lemma~\ref{lem:embed} is affine in $d$, so $F_d-F,D_d-D,C_d-C,v_d-v,\rho_d-\rho_0=O(\delta^2)$ (the square roots are taken at positive high masses). Near zero the individual square roots vary by $O(\sqrt z)$ on either branch, but reflection gives $C_d(z)=C_d+O(z)$ by even analyticity. Also $t\le\delta^3$ and $1/(B\delta)\le\delta^2$. Testing $y=0,1$ gives coercivity of $A/s+\max(Q_\kappa+sy)$ in $s=1/(vx)$, $A=C/v^2$, uniformly on coefficient compacts, so $x_\kappa$ stays in a compact positive interval. For $x$ in such an interval, the balanced integer upper construction of Theorem~\ref{thm:cross} leaves at most $H$ unused counts; its maximum is localized to bounded $y=z/\delta^2$. Taylor expansion on this compact set gives
\begin{equation}W_B(\text{construction at }x)\le L_d+t\delta[\mathcal L_\kappa(x)+O(\delta)].\label{eq:quantupper}\end{equation}
Indeed the high term uses $(1-\delta x)^{-1}=1+\delta x+O(\delta^2)$, with rounding error $O(t/B+t^2)$; the pair-sum variation is $O(tz)$, and the rescaled low term has error $O(1/(B\delta)+t/(\delta))=O(\delta^2)$ in the D formula (in G only the first term is needed). The omitted term in D at the feasible $u=v_dt$ expands as $U_d/(1-u)=F_d+F_dv_dt+t\delta Q_\kappa(y)+O(t\delta^2)$; we do not interchange maximization and minimization. Replacing $D_d$ by $D$ costs $O(\delta^2)$ in the rescaled floor, proving its rate.

For every quantified near-optimum, \eqref{eq:quantupper} gives $W_B\le L_d+O(t\delta)$. The localization in Theorem~\ref{thm:cross} uses only this upper bound, with constants uniform on the stated compacts. In detail, at $z=0$ the G lower bound $F_d+C_d/(B-n+H)$ implies $n/B=O(\delta)$. In D the omitted term at zero forces $u=O(t)$, while the high contribution is $O(t)$ and Cauchy--Schwarz implies $u(B-n)+H(1-u)\ge c/t$. Thus $u\ge ct$ and $B-n\ge cB$. Writing $h=u/t$, the lower bound at zero is at least
\[
 F_d+t[F_d h+C_d/(h(1-n/B))]-O(t^2)
 \ge F_d+2t\sqrt{F_d C_d/(1-n/B)}-O(t^2).
\]
Comparison yields $n/B=O(\delta)$. At $z=\delta^2$ the omitted mass is $F_d+O(t\delta)$; the same multiplier bounds hold there and at bounded rescaled witnesses. Cauchy--Schwarz (and the arithmetic--geometric mean in D) lower bounds omitted plus high terms by $L_d-O(t\delta)$. The remaining low term must be $O(t\delta)$, forcing $n\ge cB\delta$. Hence $x$ and the relevant $h$ lie in compact positive intervals.

For positive $a_i,b_i$, $W=\sum_i a_i$, $S\ge\sum_i b_i$, direct expansion gives
\begin{equation}\sum_i\frac{a_i^2}{b_i}-\frac{W^2}{S}=
\sum_i\frac{(a_i-Wb_i/S)^2}{b_i}+\frac{W^2}{S^2}(S-\sum_i b_i).\label{eq:deficit}\end{equation}
At bounded rescaled $y$, apply this with $a_i=\sqrt{p_i(z)}$, $b_i=q_i+\tau$, $S=1-\delta x+H\tau$, where $\tau=t$ in G and $\tau=t(1-u)/h$ in D. Then $S-\sum b_i=\ell_0$. The high term is $t\sum a_i^2/b_i$ in G, and $t/h$ times that sum in D. Since $b_i$ are bounded above, $W/S$ bounded below, and $Sa_i/W-q_i^0=O(\delta)$, the deficit contributes at least $ct(\|q-q^0\|^2+\ell_0)-O(t\delta^2)$ for a constant $c>0$ (absorbing $\tau=O(t)$). No lower bound on individual $q_i$ is needed. Expand the leading Cauchy term $t C_d(z)/S$ or $t C_d(z)/(hS)$.

Choose a maximizing $y$ of the limiting expression for the design's actual $x$. Such witnesses are uniformly bounded and are physically attainable for large $B$. In G the resulting lower bound is
\begin{equation}W_B\ge L_d+t\delta\mathcal L_\kappa(x)+ct(\|q-q^0\|^2+\ell_0)-O(t\delta^2).\label{eq:quantlower}\end{equation}
In D, before eliminating $h$, it is
\[
 F_d+t(F_dh+C_d/h)+t\delta[C_d x/h+Q_\kappa(y)+y/(hx)]
 +ct(\|q-q^0\|^2+\ell_0)-O(t\delta^2).
\]
The identity $F_dh+C_d/h-2\sqrt{F_dC_d}=F_d(h-v_d)^2/h$ supplies a uniform quadratic excess. Replacing $h$ by $v_d$ in the correction costs at most $O(t\delta|h-v_d|)$; Young's inequality absorbs this into half the excess at cost $O(t\delta^2)$. Replacing $C_d,v_d$ by their limits in the correction costs $O(t\delta^3)$. This proves \eqref{eq:quantlower} in D with the additional positive term $ct(h-v_d)^2$ (decreasing $c$ if necessary). The actual minimizing multiplier was used at the witness; no minimax interchange is needed.

Compare the upper construction at $x_\kappa$ with \eqref{eq:quantlower}. The nonnegative excess $\mathcal L_\kappa(x)-K_\kappa$ plus $c(\|q-q^0\|^2+\ell_0)/\delta$ (and $c(h-v_d)^2/\delta$ in D) is at most $O(\delta)+\eta$. On the compact positive $s$ interval, $A/s$ is uniformly strongly convex, and the tilted maximum is convex. Subgradient optimality gives quadratic growth in $s$ and hence in $x$. This proves \eqref{eq:quantx}--\eqref{eq:quantq} and the multiplier bound. Applying both risk bounds to exact optima proves \eqref{eq:quantval}.
\end{proof}
\begin{remark}[Scope and two-scale differences]
Under the companion support-gap assumption of Corollary~\ref{cor:global}, these estimates apply to all global optima and quantified near optima after identifying the equivalent supports; the separation is uniform because $d\to0$ on scaled compacts. For general $\eta\to0$, $q-\rho_0=O(\delta+\sqrt{\delta\eta})$, not necessarily $O(\delta)$. For a sequence $\kappa_B\to\kappa_\infty$, comparison with the limiting vector adds its coefficient discrepancy, by local Lipschitz stability below; no rate of coefficient convergence is assumed. On scaled compacts, finite differences of the normalized optimal value and any selected exact normalized low counts differ from the corresponding limiting finite differences by $O(\delta/|\epsilon|)$ and $O(\sqrt\delta/|\epsilon|)$ for a step $\epsilon$ in a fixed direction. These permit two-scale directional estimates, not differentiation of finite-integer-budget optimizers or of an asymptotic remainder.
\end{remark}

Classical approximate-to-exact design rounding is studied in \cite{PR}. The next result uses the particular singular scale and reflection symmetry of this model, not a novelty claim for rounding itself.
\begin{theorem}[Sharper three-mode Gaussian expansion]\label{thm:three-rate}
In G for $r=2$, let $\delta=B^{-1/3}$, $b=1+\kappa\delta^2$, $C=9/4$, and let $x_0=x_\kappa$ be the unique positive root of $2Cx_0^3-\kappa x_0-1=0$. Uniformly on compact $\kappa$ sets, every fixed-support integer optimum satisfies
\begin{align}
 n&=x_0 B^{2/3}-a_\kappa B^{1/3}+O(1),\label{eq:threencount}\\
 a_\kappa&=\frac{2Cx_0+x_0^{-2}}{2C/x_0+1/(2x_0^4)}>0,\nonumber\\
 W_B^*&=L_d+\delta^4\left[K_\kappa-Cx_0^2\delta+O(\delta^2)\right].\label{eq:threeval}
\end{align}
Thus the normalized count error is $\Theta(\delta)$ and the normalized risk error relative to $K_\kappa$ is $\Theta(\delta)$ for fixed $\kappa$. The E26 general value rate is attained in this example. The general count rate in Theorem~\ref{thm:quant} need not be sharp. No corresponding sharp D estimate is asserted here.
\end{theorem}
\begin{proof}
Here $U=2-b/8+(b-1)z-bz^2$, $p_{\rm low}=z$, and the high pair sum is $1+b/8-bz+bz^2$. Reflection interchanges the high masses. For any low count $n$ the average of the risks at reflected phases, followed by convexity of the reciprocal function, gives a lower bound by the risk with equal real high counts $(B-n)/2$ (using the whole remaining budget only lowers it). Maximize this bound over $z\in[0,1]$. With $n=xB\delta=x\delta^{-2}$, set
\[
 h=\frac{2\delta^3}{1-\delta x+2\delta^3},\qquad l=\frac{\delta^2}{x+\delta^2}.
\]
The relaxed risk is the maximum of the quadratic $F_d+(1+b/8)h+(b-1+l-bh)z-b(1-h)z^2$. On compact positive $x$ intervals, for sufficiently small $\delta$, its maximum is at $z=(b-1+l-bh)_+/[2b(1-h)]$ (less than one). Subtract $L_d=F_d+C_d\delta^3$, $C_d=2(1+b/8)$, and divide by $\delta^4$. The exact normalized relaxed objective is
\begin{equation}
 f_\delta(x)=\frac{C_d(x-2\delta^2)}{1-\delta x+2\delta^3}
 +\frac{\big(\kappa+1/(x+\delta^2)-2b\delta/(1-\delta x+2\delta^3)\big)_+^2}{4b(1-h)}.\label{eq:threeexact}
\end{equation}
At $x_0$ the active argument of the positive part is $\kappa+1/x_0=2Cx_0^2>0$. Positivity holds on a common neighborhood of the minimizers for compact $\kappa$. In that neighborhood the function is analytic in $x,\delta$, with uniform expansion (including two $x$ derivatives)
\[
 f_\delta(x)=\mathcal L_\kappa(x)+\delta M_\kappa(x)+O(\delta^2),\qquad
 M_\kappa(x)=Cx^2-\kappa-1/x.
\]
Indeed $C_d=C+O(\delta^2)$ and $b(1-h)=1+O(\delta^2)$. The derivative of $\mathcal L$ is $C-(\kappa+1/x)/(2x^2)$ there and at $x_0$ its second derivative is $2C/x_0+1/(2x_0^4)>0$. The implicit function theorem (uniformly by compactness) gives a stationary point $x_\delta=x_0-a_\kappa\delta+O(\delta^2)$ with local uniform quadratic growth. Also $M_\kappa(x_0)=-Cx_0^2$.

By Theorem~\ref{thm:quant}, all integer optima lie in this neighborhood for large $B$. Choose an integer $n'$ within distance one of $B\delta x_\delta$ with the same parity as $B$. The two high counts $(B-n')/2$ are then positive integers, so the relaxed bound is exactly attained at $x'=n'/(B\delta)$, with $|x'-x_\delta|\le\delta^2$. Since $f'_\delta(x_\delta)=0$, its excess is $O(\delta^4)$. Every integer optimal risk is at least $L_d+\delta^4 f_\delta(x)$ and no larger than the parity construction. Local quadratic growth forces $|x-x_\delta|=O(\delta^2)$ for every optimum, not just for a particular rounded design. Thus $n=x_0\delta^{-2}-a_\kappa\delta^{-1}+O(1)$. The normalized optimum differs from $f_\delta(x_\delta)$ by $O(\delta^4)$; expansion of its value gives \eqref{eq:threeval}. Both coefficients are nonzero, proving the stated orders.
\end{proof}
\begin{remark}
At $\kappa=0$, $x_0=(2/9)^{1/3}$ and $a_0=4x_0^2/3$. The count correction is negative: the leading law alone overestimates the low count by order $B^{1/3}$, even though the exact count is within a bounded discrepancy of the two-term expansion. The parity argument proves a bound for every exact optimum without a uniqueness claim or the assertion that every optimizing high pair is exactly balanced.
\end{remark}

\section{Convex duality and coexistence intervals}\label{sec:convex}
For the rest of the paper take any $r\ge2$, $D,C,v>0$ and set $A=C/v^2>0$, $k=\kappa_1$, $P(y)=Q(y)-ky$. Let
\begin{align}
 M(\lambda)&=\max_{y\ge0}\{P(y)+\lambda y\},\quad
 Y(\lambda)=\argmax_{y\ge0}\{P(y)+\lambda y\},\\
 K(k)&=\min_{s>0}\{A/s+M(k+s)\},\qquad s=1/(vx).
\end{align}
We hold higher coefficients fixed here; Section~\ref{sec:multivar} treats their variation. Write $\widehat P$ for the least concave majorant of $P$ on the half-line, equivalently the supremum of finite probability mixtures with prescribed mean.
\begin{theorem}[Dual value and balance]\label{thm:dual}
There is a unique continuous minimizer $s(k)>0$. For $\lambda=k+s(k)$, $\mu=A/s(k)^2=Cx(k)^2$ satisfies
\begin{equation}\min Y(\lambda)\le\mu\le\max Y(\lambda).\label{eq:balance}\end{equation}
This condition is necessary and sufficient. Moreover
\begin{equation}K(k)=\max_{y\ge0}\{\widehat P(y)+ky+2\sqrt{Ay}\},\label{eq:dual}\end{equation}
with unique maximizing mean $\mu$. At most two actual phase locations suffice to attain the value in a probability-mixture representation.
\end{theorem}
\begin{proof}
The negative leading coefficient localizes all maximizers of $M$ uniformly on compact parameter intervals. Its left/right derivatives are the minimum/maximum of $Y$ by comparison at old and new maximizers (or Danskin's theorem). The function $A/s+M(k+s)$ is strictly convex, and coercive at zero by $M\ge P(0)=0$, at infinity by testing $y=1$. Local uniform coercivity gives continuity and the subgradient condition \eqref{eq:balance}. Any finite probability mixture with mean $y$ has $\langle P\rangle+(k+s)y\le M(k+s)$ and $2\sqrt{Ay}\le A/s+sy$. Therefore the right side of \eqref{eq:dual} is bounded above by $K$. At the minimizer mix the extreme contacts in $Y$ with mean $\mu$; the inequalities both become equalities. Strict concavity of $2\sqrt{Ay}$ makes the maximizing mean unique. No randomization of the physical adversary is required.
\end{proof}
\begin{theorem}[Coexistence intervals]\label{thm:interval}
If $Y(\lambda_0)$ has extremes $0\le a<b$, then it is the active set at the allocation optimum exactly for
\begin{equation}k\in I_{\lambda_0}=\left[\lambda_0-\sqrt{A/a},\ \lambda_0-\sqrt{A/b}\right],\label{eq:I}\end{equation}
where a zero $a$ denotes an unbounded left endpoint. Throughout this interval
\[s=\lambda_0-k,\quad x=1/[v(\lambda_0-k)],\quad K=M(\lambda_0)+A/(\lambda_0-k).\]
The intervals are disjoint and ordered. Globally $s$ strictly decreases, $\mu$ strictly increases, $\lambda$ is nondecreasing and $K\in C^1$ with $K'=\mu$. On any open region with unique maximizing location, $\mu>0$ and
\begin{equation} k=-P'(\mu)-\sqrt{A/\mu}.\label{eq:implicit}\end{equation}
These branches are analytic.
\end{theorem}
\begin{proof}
Condition \eqref{eq:balance} gives exactly \eqref{eq:I}. If $\lambda_1<\lambda_2$, summing maximizing inequalities orders every member of $Y(\lambda_1)$ below every member of $Y(\lambda_2)$. A positive common member is impossible by stationarity. For $k_2>k_1$, subgradient monotonicity excludes $s_2>s_1$ and excludes $\lambda_2<\lambda_1$. Equality $s_2=s_1$ would require a common positive subgradient at two different slopes; the ordering would then force a common positive contact. Thus $s_2<s_1$. Comparing the value at the two optimizing $\lambda$ values in the expression $A/(\lambda-k)+M(\lambda)$ and using continuity gives $K'=A/s^2$. In the unique region $\mu$ is a positive maximizer, yielding \eqref{eq:implicit}, whose derivative with respect to $\mu$ equals $-P''(\mu)+\sqrt A/(2\mu^{3/2})>0$. The inverse function theorem yields analyticity. The implicit equation alone does not establish global maximality.
\end{proof}

\section{Sharp degree bounds and examples}\label{sec:degree}
\begin{theorem}[Sharp counts]\label{thm:counts}
For any slope, $|Y(\lambda)|\le\lfloor(r+1)/2\rfloor$. Across all slopes with multiple contacts,
\begin{equation}\sum_{\lambda:|Y(\lambda)|>1} (|Y(\lambda)|-1)\le\lfloor(r-1)/2\rfloor.\label{eq:count}\end{equation}
The two bounds and the bound on the number of distinct coexistence intervals implied by \eqref{eq:count} are sharp.
\end{theorem}
\begin{proof}
The nonzero degree-$r$ polynomial $M(\lambda)-P(y)-\lambda y$ is nonnegative on $[0,\infty)$, with each positive root of even multiplicity at least two and a root at zero of multiplicity at least one. This yields the first bound. Between consecutive contacts the tilted polynomial lies strictly below its common endpoint value, so $P''>0$ somewhere in that gap. All gaps are ordered by the preceding monotonicity; between successive gaps is a positive contact with $P''\le0$. They require different positive components of $P''$. The degree $r-2$ polynomial $P''$ has negative leading coefficient; $q$ positive components require at least $2q-1$ zeros counted with multiplicity, since only a component incident to zero may lack a positive left endpoint and a shared endpoint has even multiplicity. Thus $q\le\lfloor(r-1)/2\rfloor$. This applies to any finite collection of slopes, proving finiteness and the bound.

For odd $r=2m+1$ take $H(y)=D y\prod_{i=1}^m(y-a_i)^2$ with $0<a_1<\cdots<a_m$; for even $r=2m$ take $H(y)=D\prod_{i=1}^m(y-a_i)^2$. Set $P=H(0)-H(y)+H'(0)y$, $\lambda_0=-H'(0)$. Its contacts are precisely the chosen roots, so the first bound and \eqref{eq:count} are saturated at one slope. A suitable $s_0>0$ makes $A/s_0^2$ lie between the extreme contacts, and set $k=\lambda_0-s_0$.

To attain the number of \emph{distinct} intervals, perturb $P$ to $P_\epsilon=P-\epsilon y^2$ for $r\ge3$. All positive base contacts are nondegenerate; zero, if present, has a strictly negative right derivative. The local maxima and heights near the base depend analytically on $(\lambda,\epsilon)$; uniform tail coercivity and the strict gap away from the contact neighborhoods localize all global maxima there. Order the base contacts as $b_i$. The heights of two adjacent branches agree at an analytic slope $\lambda_i(\epsilon)=\lambda_0+\epsilon(b_i+b_{i+1})+O(\epsilon^2)$ by the implicit function theorem. At that slope, the height of any other branch relative to branch $i$ is $-\epsilon(b_j-b_i)(b_j-b_{i+1})+O(\epsilon^2)<0$ for sufficiently small positive $\epsilon$. Hence all adjacent pairs yield distinct slopes, each with exactly two contacts, attaining the interval bound. For $r=2$ there are no ties. Lemma~\ref{lem:embed} realizes the corresponding finite scaled coefficients in harmonic phase perturbations.
\end{proof}
\begin{remark}[Triple coexistence]
For $r=5$, $D=128/105$, choose $Q(y)=-D y(y-1)^2(y-4)^2-4y$. At $s=4$, the maximizing locations are $0,1,4$. In G, $16<C<48$ so $\mu=C/16\in(1,3)$; in D, $A=F=24/5$ so $\mu=3/10$. Both satisfy \eqref{eq:balance}; thus $s=4$, $x=1/(4v)$ and $K=A/4$ exactly in the limiting problem. This is not a claim of exact finite-budget triple coexistence.
\end{remark}

\section{Endpoint regularity and screening of fractional singularities}\label{sec:endpoint}
Consider a finite endpoint $k_0=\lambda_0-\sqrt{A/y_0}$ of a coexistence interval, corresponding to its positive extreme contact $y_0$. Write $R_0(y)=M_0-P(y)-\lambda_0 y$, $M_0=M(\lambda_0)$. Nonnegativity gives exact even multiplicity $m\ge2$ at $y_0$: $R_0(y_0+w)=cw^m+O(w^{m+1})$, $c>0$.
\begin{theorem}[Sharp endpoint regularity]\label{thm:endpoint}
Let $K_t(k)=M_0+A/(\lambda_0-k)$ denote the analytic extension of the tie formula, and $K_u$ the neighboring unique-phase branch. Put $h=k-k_0$, $g=\sqrt A/(2y_0^{3/2})$. On the unique side,
\begin{equation}K_u-K_t=-J h^m+O(|h|^{m+1}),\qquad
 J=\begin{cases}c/[g(g+2c)],&m=2,\\ c/g^m,&m\ge4.\end{cases}\label{eq:jump}\end{equation}
Hence $K\in C^{m-1}$ but not $C^m$ at $k_0$, and the unique-side $m$th derivative minus the tie-side derivative is $-m!J$. The allocation $x$ is $C^{m-2}$ but not $C^{m-1}$. Before optimizing allocation, on the outward side at the same contact,
\begin{equation}
 M(\lambda_0+\eta)=M_0+y_0\eta+(m-1)c\left(\frac{|\eta|}{mc}\right)^{m/(m-1)}+o(|\eta|^{m/(m-1)}).\label{eq:fraction}
\end{equation}
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:counts} the tie intervals are finite in number; their finite endpoints are separated. The neighboring positive unique maximizer $y=\mu$ converges to $y_0$ on its outward side. With $q(y)=\sqrt{A/y}$, stationarity and balance give exactly
\[
 \lambda=\lambda_0+R_0'(y),\quad s=q(y),\quad k=\lambda_0-q(y)+R_0'(y).
\]
At this $k$, $K_u=M_0-R_0(y)+\sqrt{Ay}+yR_0'(y)$, whereas $K_t=M_0+\sqrt{Ay}/(1-R_0'/q)$. Subtraction gives the exact identity
\begin{equation}K_u-K_t=-R_0(y)-\frac{y R_0'(y)^2}{q(y)-R_0'(y)}.\label{eq:identity}\end{equation}
The last denominator is positive locally. The analytic map from $y$ to $k$ has derivative $g+2c$ at $y_0$ if $m=2$, and $g$ otherwise. Thus $w=h/(g+2c)+O(h^2)$ or $h/g+O(h^2)$, respectively. For $m=2$ the coefficient of $w^2$ in \eqref{eq:identity} is $-c(1+2c/g)$; for $m\ge4$ the second term has order $2m-2>m$. The analytic inverse function theorem gives convergent expansions and \eqref{eq:jump}. Since $K'=\mu$ and $x=\sqrt{\mu/C}$ with positive $\mu$, the allocation has the asserted differentiability. In particular the first differing derivatives of $x$ are not inferred merely by differentiating an uncontrolled remainder.

For the tilted maximum on the outward side, monotonicity and compactness imply a unique maximizer tending to $y_0$, and stationarity gives $\eta=mc w^{m-1}+O(w^m)$. Substitution into $\eta w-R_0(y_0+w)$ yields \eqref{eq:fraction}. The comparison is with the respective one-sided supporting tangent; the two tangent slopes at a tie need not coincide. Under the allocation map, $\eta=R_0'(y)=mc(h/g)^{m-1}+O(|h|^m)$ for $m\ge4$, explaining the integer order of the optimized mismatch.
\end{proof}
\begin{corollary}[Realizable endpoint orders]
Every finite endpoint has even $m\le r-1$. If both extreme contacts are positive, or if it is a finite left endpoint, $m\le r-2$. Every even multiplicity in these respective ranges is attainable.
\end{corollary}
\begin{proof}
There is at least one other contact, of multiplicity at least one at zero or at least two if positive. Degree counting proves the bounds. For a right endpoint with the other contact zero choose $R_0=D y(y-b)^m(1+y)^{r-m-1}$, $b>0$. For two positive contacts choose $R_0=D(y-a)^m(y-b)^2(1+y)^{r-m-2}$, $0<a<b$, interchanging the exponents for a right endpoint. Put $P=R_0(0)-R_0+R_0'(0)y$, $\lambda_0=-R_0'(0)$. This gives the required contacts and leading coefficient. The finite endpoint and local regularity then follow from Theorems~\ref{thm:interval} and \ref{thm:endpoint}. The physical embedding applies at each fixed degree and scaled perturbation.
\end{proof}
\begin{remark}[Explicit fourth-order mismatch]
At $r=5$, $R_0=(128/105)y(y-1)^4$ gives a right endpoint with $m=4$. In D $A=24/5$, $y_0=1$, $g=\sqrt{24/5}/2$. Thus $J=160/189$. The optimized value is $C^3$ but not $C^4$, while the unoptimized tangent remainder has exponent $4/3$. All statements refer to the scaled limiting coefficient, not derivatives of the finite-$B$ risk.
\end{remark}

\section{Joint perturbations and the moment polytope}\label{sec:multivar}
We now allow every lower coefficient $\boldsymbol\kappa=(\kappa_1,\ldots,\kappa_{r-1})$ to vary, keeping $A,D$ fixed. Write $K(\boldsymbol\kappa)=\min_{s>0}\{A/s+\max_{y\ge0}(Q(y)+sy)\}$. Let $s_*$ be its unique minimizer, $Y$ the corresponding active set, and $\mu=A/s_*^2$. For $Y=\{y_1<\cdots<y_q\}$ define the probability polytope
\begin{equation}\mathcal W=\{w_i\ge0:\ \sum_i w_i=1,\ \sum_i w_i y_i=\mu\}.\label{eq:W}\end{equation}
\begin{theorem}[Full subdifferential]\label{thm:moments}
The function $K$ is finite convex on $\R^{r-1}$. Its subdifferential is exactly
\begin{equation}\partial K(\boldsymbol\kappa)=\left\{\left(\sum_i w_i y_i^\ell\right)_{\ell=1}^{r-1}:w\in\mathcal W\right\}.\label{eq:subdiff}\end{equation}
The directional derivative is the maximum pairing with this polytope. Its extreme values in each direction can be certified by at most two locations. If $q\ge2$ and $y_1<\mu<y_q$, the subdifferential has affine dimension $q-2$; if $q=1$ or $\mu$ is an extreme contact, it is a singleton. Thus $K$ is differentiable jointly precisely when $q\le2$ or the balance is an extreme contact. It always has a unique first-coordinate partial derivative $\mu$.
\end{theorem}
\begin{proof}
For a finitely supported probability mixture $\nu$ with mean $m_1$, the supporting-line and arithmetic-geometric mean argument in Theorem~\ref{thm:dual} gives
\begin{equation}\int Q\,d\nu+2\sqrt{A m_1}\le K(\boldsymbol\kappa).\label{eq:mix}\end{equation}
Equality holds exactly for mixtures supported on $Y$ with mean $\mu$, and a two-location mixture attains equality. Therefore $K$ is a supremum of affine functions of $\boldsymbol\kappa$ and is convex. Every moment vector in \eqref{eq:subdiff} is a subgradient by testing its equality mixture at new parameters.

For the reverse inclusion, take a direction $h$ and $\epsilon\downarrow0$. The minimizing $s$ and active locations at $\boldsymbol\kappa+\epsilon h$ stay in compact sets, by the same coercivity estimates used in Theorem~\ref{thm:dual}, uniformly near $\boldsymbol\kappa$. The minimizer depends continuously on all coefficients by uniqueness. Select at each perturbed point a two-location equality mixture. Along a subsequence it converges to an equality mixture at the base parameter: the locations and weights are bounded and the equality value is continuous by finite convexity. Using its affine dependence in \eqref{eq:mix} gives an upper bound on the difference quotient by the pairing with its perturbed moment vector. Testing any base equality mixture gives the reverse lower bound. Consequently the directional derivative equals the support function of the compact convex moment image of $\mathcal W$. This identifies the entire subdifferential (a closed convex set is determined by its support function). A linear objective on $\mathcal W$ is maximized at a vertex, with at most two positive weights because the constraints have rank two for distinct contacts.

For an interior mean and $q\ge2$, a strictly positive feasible weight vector exists: give each nonextreme location a small positive weight and use the extremes to balance the remainder. Hence $\mathcal W$ has affine dimension $q-2$. The moment map is injective there: if two weight vectors share moments of degrees $0,\ldots,r-1$, the first $q$ moments form a nonsingular Vandermonde system, since the bound $q\le\lfloor(r+1)/2\rfloor\le r$ holds. At an extreme mean, only that point can have positive weight. The singleton criterion follows, as does the first-coordinate derivative. The convex subgradient characterization gives joint differentiability at every singleton.
\end{proof}
\begin{corollary}[A sharp quadratic-direction corner]\label{cor:quad}
For $q\ge3$ and $y_1<\mu<y_q$, the right derivative with respect to $\kappa_2$ is strictly larger than the left derivative. With neighboring contacts $a\le\mu\le b$ and extremes $l=y_1$, $h=y_q$ (take $a=b=\mu$ at a contact), these derivatives are respectively
\begin{equation} (l+h)\mu-lh,\qquad (a+b)\mu-ab.\label{eq:quadratic}\end{equation}
\end{corollary}
\begin{proof}
For each contact, $y^2\le(l+h)y-lh$, with equality at the extremes. For contacts outside the open interval $(a,b)$ one has $y^2\ge(a+b)y-ab$. Both bounds are attained by mixtures on the corresponding pairs. The upper chord lies strictly above the piecewise adjacent chord at any interior mean when an intermediate contact exists. This proves the strict difference by Theorem~\ref{thm:moments}.
\end{proof}
\begin{remark}[Triple-tie example revisited]
Use the $r=5$ example of Section~\ref{sec:degree} in D, with $A=24/5$, $s_*=4$, $Y=\{0,1,4\}$ and $\mu=3/10$. The two moment witnesses for the quadratic direction are $(7/10,3/10,0)$ and $(37/40,0,3/40)$. The left and right derivatives are $3/10$ and $6/5$; their difference is $9/10$. The first-coordinate partial derivative is $3/10$ from both sides. Thus smoothness along the first perturbation does not imply smoothness jointly. These are derivatives of the limiting coefficient with $A,D$ held fixed, not derivatives of the full physical risk with its perturbation-dependent baseline.
\end{remark}

\subsection{Stability and directional response of the optimal allocation}\label{sec:response}
General parametric sensitivity and changes of active sets have a substantial literature \cite{Shapiro,Bonnans,Stechlinski,Dempe,DTN}. In particular, directional solution derivatives and subdifferential formulas in convex minimax programming have precedents. The contribution claimed here is the explicit contact-dependent rule and classification for the specified polynomial family, rather than a general sensitivity theorem. We use a direct scalar argument, without asserting novelty of directional differentiability itself or an exhaustive comparison of regularity hypotheses. The following results concern the limiting problem with $A,D,v$ fixed, not derivatives of the physical finite-budget optimum. They distinguish the continuity of allocation from the possible nondifferentiability of the optimized risk.
\begin{theorem}[Lipschitz allocation stability]\label{thm:lip}
Let $Q_1,Q_2$ be two allowed polynomials, with minimizing multipliers $s_1,s_2$ and corresponding active sets $Y_1,Y_2$. If both active sets are contained in $[0,L]$, then
\begin{equation}
 |s_2-s_1|\le\max_{0\le y\le L}|Q_2'(y)-Q_1'(y)|.\label{eq:lip}
\end{equation}
Consequently $s$, $x=1/(vs)$ and $\mu=A/s^2$ are locally Lipschitz in the full coefficient vector. The constant one in \eqref{eq:lip} is sharp over the class (already for degree three).
\end{theorem}
\begin{proof}
Write $H=Q_2-Q_1$ and let $L_H=\max_{[0,L]}|H'|$. If $s_2-s_1>L_H$, then $H(y)+(s_2-s_1)y$ is strictly increasing on $[0,L]$. For every $a\in Y_1$, $b\in Y_2$, add the two maximizing inequalities to obtain $H(b)+(s_2-s_1)b\ge H(a)+(s_2-s_1)a$. Hence $b\ge a$. Balance implies $\mu_2\ge\mu_1$, contrary to $\mu_i=A/s_i^2$ and $s_2>s_1$. Interchange the indices for the other bound. Local uniform coercivity from Theorem~\ref{thm:dual} supplies a common upper bound for active locations and bounds the minimizing multipliers away from zero. On a coefficient compact set, $L_H\le\sum_{\ell=1}^{r-1}\ell|\Delta\kappa_\ell| L^{\ell-1}$. Composition with the two smooth functions of $s$ proves the assertion. For sharpness use any coexistence interval with nonempty interior, and a sufficiently small linear perturbation $H(y)=c y$ of the first coefficient within that interval. Then $s_2=s_1-c$ by Theorem~\ref{thm:interval}.
\end{proof}
\begin{corollary}[Uniform limiting statements on coefficient compact sets]\label{cor:uniform}
For the physical family and fixed $r$, the normalized risk convergence in Theorem~\ref{thm:cross} is uniform for scaled coefficient vectors $\boldsymbol\kappa$ in any compact subset of $\R^{r-1}$. The low-count convergence to $x_*(\boldsymbol\kappa)$ is uniform over all designs whose risk is within $\eta_B t\delta$ of the fixed-support optimum, for any $\eta_B\to0$ with $\eta_B\ge0$. High proportions converge uniformly as well. The global-support version has the same companion-gap condition as Corollary~\ref{cor:global} (using the appropriate translated coordinates).
\end{corollary}
\begin{proof}
If any assertion fails, choose a sequence of budgets tending to infinity and coefficient vectors in the compact set, with a violating design where applicable. Pass to a subsequence with coefficient vector converging to $\boldsymbol\kappa_0$. The sequential form of Theorem~\ref{thm:cross} gives convergence to the value and count at $\boldsymbol\kappa_0$. Finite convexity gives continuity of $K$; Theorem~\ref{thm:lip} gives continuity of the optimal allocation. The contradiction proves uniformity. For global selection the finitely many non-target floors have a common positive separation for all sufficiently small physical perturbations, as in Corollary~\ref{cor:global}; all scaled vectors in a compact set give such small perturbations uniformly. This is a value and optimizer statement, not derivative convergence or a convergence rate.
\end{proof}

For a polynomial direction $H$ of degree at most $r-1$ with zero constant term, set
\begin{equation}
 J_H=\argmin_{a\in\R}\max_{y\in Y}\{H(y)+a(y-\mu)\}.\label{eq:JH}
\end{equation}
Let $U_H,L_H$ denote the upper concave and lower convex polygonal envelopes of the finite contact data $(y_i,H(y_i))$. These are not the envelopes of the full polynomial. The next theorem resolves also the cases of a polygonal corner and an extreme balance.
\begin{theorem}[Complete directional response]\label{thm:response}
The set $J_H$ is a nonempty closed interval, possibly a point, a half-line or $\R$. The right Hadamard directional derivative $a(H)=\lim_{\epsilon\downarrow0}(s(Q+\epsilon H)-s(Q))/\epsilon$ exists. If $J_H$ is a singleton, $a(H)$ is its element. Otherwise $\mu\in Y$ and
\begin{align}
 J_H&=[l_H,u_H],\quad l_H=\max_{y\in Y,\,y<\mu}\frac{H(y)-H(\mu)}{\mu-y},\quad
 u_H=\min_{y\in Y,\,y>\mu}\frac{H(\mu)-H(y)}{y-\mu},\label{eq:Jends}\\
 a(H)&=\operatorname{proj}_{J_H}\left(-\frac{H'(\mu)}{1-2\mu Q''(\mu)/s}\right).\label{eq:project}
\end{align}
Use $-\infty,+\infty$ for missing lower and upper bounds. The projection rule holds also for a nonempty singleton given by \eqref{eq:Jends}. At an interior balance, $J_H$ is the negative superdifferential of $U_H$ at $\mu$; if the envelope is differentiable this reduces to $a(H)=-U_H'(\mu)$. The signed left response is $-a(-H)$; the right responses of $x$ and $\mu$ are $-a(H)/(vs^2)$ and $-2\mu a(H)/s$. No joint differentiability is assumed.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:lip} the difference quotients $a_\epsilon$ are bounded. Along a subsequence tending to $a$, take convergent subsequences of the smallest and largest perturbed maximizing locations $z_\epsilon$. Their limits belong to $Y$ by compactness and continuity. For any $y\in Y$, the maximizing inequality and $Q(z_\epsilon)+s z_\epsilon\le\max(Q+sy)$ give
\[
 H(z_\epsilon)+a_\epsilon z_\epsilon\ge H(y)+a_\epsilon y.
\]
Both limiting witnesses thus maximize $H(y)+ay$ on $Y$, and their interval contains $\mu$ by balance. This is the zero-subgradient condition for \eqref{eq:JH}, including at extreme means. Every cluster point belongs to $J_H$; in particular $J_H$ is nonempty. For an interior mean, supporting lines to the polygon give the negative superdifferential characterization. A singleton already proves convergence.

If $J_H$ has nonempty interior, the maximum of finitely many affine functions is constant there. One affine piece must have slope zero, hence $\mu\in Y$, and the minimum is $H(\mu)$. The inequalities for every other contact give \eqref{eq:Jends}. At each finite strict interior point $a$ of $J_H$, $\mu$ is the unique maximizer of $H(y)+ay$ on $Y$.

Test the trial multiplier $s+\epsilon a$ at such an interior point. Every maximizer $z_\epsilon$ of the trial polynomial tends to $\mu$, by the same comparison as above. It is eventually positive. Write $h=z_\epsilon-\mu$ and $R(y)=\max(Q+sy)-Q(y)-sy$. At the isolated positive zero $\mu$, $R(\mu+h)=ch^m+O(|h|^{m+1})$ with $c>0$ and even $m\ge2$. Stationarity gives
\[
 mc h^{m-1}+O(|h|^m)=\epsilon[H'(\mu+h)+a].
\]
The trial balance is $A/(s+\epsilon a)^2=\mu-2\mu\epsilon a/s+O(\epsilon^2)$. Put $b=-H'(\mu)/(1-2\mu Q''(\mu)/s)$; the denominator is at least one. For $m=2$, stationarity gives $h=O(\epsilon)$ and
\[
 \frac{z_\epsilon-A/(s+\epsilon a)^2}{\epsilon}\longrightarrow
 \frac{H'(\mu)+(1+4c\mu/s)a}{2c}.
\]
For $m\ge4$, $Q''(\mu)=0$, and if $a\ne b$, $h/\epsilon^{1/(m-1)}$ converges to the real odd root of $(H'(\mu)+a)/(mc)$. The balance displacement is $O(\epsilon)$ and negligible on this scale. Thus for either multiplicity and $a\ne b$ all trial maximizing locations lie strictly below their balance if $a<b$, and strictly above if $a>b$, for sufficiently small $\epsilon$. Uniformity over the trial maximizers follows by the same subsequence argument; their uniqueness is not required.

The trial objective has strictly negative subgradients in the former case and strictly positive ones in the latter. Its unique minimizer is respectively to the right or left of the trial point. Testing every finite interior $a$ on either side of $b$ and using cluster membership in $J_H$ forces the limit to be the projection in \eqref{eq:project}. This covers bounded intervals, half-lines and the whole real line. The case of a singleton from \eqref{eq:Jends} is immediate. Applying the result to $-H$ gives the signed left derivative. For $H_\epsilon\to H$ in coefficient norm, the estimate in Theorem~\ref{thm:lip} on a common compact interval shows that the difference of the two quotients is bounded by $\sup|H_\epsilon'-H'|\to0$. This proves the Hadamard assertion. Smooth composition gives the two other responses.
\end{proof}

For the value, Theorem~\ref{thm:moments} gives $K'_+(H)=U_H(\mu)$ and $K'_-(H)=L_H(\mu)$ (using the sole height for a singleton). For an interior mean, these agree exactly when the contact heights are affine in $y$, since the feasible weight polytope has a strictly positive point. In contrast the multiplier response can depend on the local derivative $H'(\mu)$ as well as on all contact heights.

\begin{corollary}[Joint differentiability classification]\label{cor:jointdiff}
For the full vector of lower coefficients at fixed $A,D,v$, the maps $s,x,\mu$ are Fr\'echet differentiable at a parameter if and only if either $q=1$, or $q=2$ and $y_1<\mu<y_2$. In contrast, $K$ is differentiable if and only if $q\le2$ or $\mu$ is an extreme contact. Thus at a positive extreme balance with $q\ge2$, the value is differentiable but the allocation is not. The directional derivative map $H\mapsto a(H)$ is continuous, positively homogeneous and piecewise linear with finitely many pieces.
\end{corollary}
\begin{proof}
For $q=1$, $J_H=\R$ and \eqref{eq:project} is linear in $H$. For $q=2$ with strict interior balance, $a(H)$ is the negative chord slope, again linear. A Hadamard directional derivative which is linear in finite-dimensional coefficient space is the Fr\'echet derivative: otherwise take a violating sequence of normalized directions and a convergent subsequence on the unit sphere. Composition with the smooth invertible transformations of $s$ preserves differentiability.

For the converse we can prescribe all contact heights, and also $H'(\mu)$ when $\mu\in Y$ and $q\ge2$. Indeed $q\le\lfloor(r+1)/2\rfloor\le r-1$ for $r\ge3$. Interpolate the heights by a polynomial of degree at most $q-1$ and add a multiple of $\prod_i(y-y_i)$; its derivative at a contact is nonzero. Subtracting a constant makes the constant term zero without changing any slope or derivative. For an extreme mean with $q\ge2$, choose all heights equal and a nonzero derivative at $\mu$. Then $J_H=J_{-H}$ is a half-line bounded by zero. Projection sends one of the two opposite local responses to zero and leaves the other nonzero. Thus $a(H)+a(-H)\ne0$.

For $q\ge3$ and an interior mean not in $Y$, give one nonextreme contact height one and the others zero. The upper polygon has two nonhorizontal edges meeting at the raised point. The mean is not that point, so $a(H)\ne0$. For the reversed direction the upper polygon is horizontal, so $a(-H)=0$. If the interior mean is itself a contact, raise only that contact. The interval \eqref{eq:Jends} contains zero in its strict interior. Prescribe $H'(\mu)$ to give a nonzero local response within it. The reversed direction still has a horizontal upper polygon, with unique response zero. Again the directional response is not odd, excluding a linear derivative. The value classification is Theorem~\ref{thm:moments}.

Finally, the stability bound applied to $Q+\epsilon H_1,Q+\epsilon H_2$ and then divided by $\epsilon$ proves continuity of the direction map in coefficient norm. It is positively homogeneous by rescaling $\epsilon$. In a singleton case $a(H)$ is one of the negative slopes between two distinct contact heights (a breakpoint of the maximum of affine functions); in a projection case it is either the local linear form or a finite endpoint from \eqref{eq:Jends}. It is therefore a continuous selection from finitely many linear forms. On each open cell of the hyperplane arrangement where these forms change order, it must select the same form, and continuity extends that selection to the cell closure. This establishes the piecewise-linear assertion.
\end{proof}

\begin{remark}[A smooth value with a nonsmooth allocation]\label{rem:extreme}
In the physical scaling with $r=3$ in D, take $A=F=17/6$, $D=16/15$, $s=4$ and $\mu=A/16=17/96$. Set $Q=-D y(y-\mu)^2-4y$, so $Y=\{0,\mu\}$, with balance at the positive extreme. For $H=y(y-\mu)$ the two heights vanish, hence both signed value derivatives are zero. The interval is $[0,\infty)$ for either sign of $H$. The local form is $-\mu/(1+4D\mu^2/s)$ for $H$, and its opposite for $-H$. Consequently $a(H)=0$ but $a(-H)=\mu/(1+4D\mu^2/s)>0$. This realizes the strict difference between the differentiability criteria using only two contacts; the physical embedding is Lemma~\ref{lem:embed}. All these derivatives are of the limiting problem.
\end{remark}

\begin{proposition}[An exact second-order corner at an extreme balance]\label{prop:extreme2}
Let $D,A,s_0>0$, $\mu=A/s_0^2$, $Q_0(y)=-D y(y-\mu)^2-s_0y$, and $H(y)=y(y-\mu)$. For the family $Q_\epsilon=Q_0+\epsilon H$, the optimal multiplier satisfies, for all sufficiently small positive $\epsilon$,
\[
 s(\epsilon)=s_0-\frac{\epsilon^2}{4D},\qquad
 Y(\epsilon)=\{0,\mu+\epsilon/(2D)\},\qquad
 K(\epsilon)=\frac{A}{s_0-\epsilon^2/(4D)}.
\]
For sufficiently small negative $\epsilon$, the active set is a singleton, and $s(\epsilon)$ is the analytic solution near $s_0$ of
\[
 Q_\epsilon'(A/s^2)+s=0.
\]
The value along this path is $C^1$ but not $C^2$ at zero. Its first derivative there is zero, and its one-sided second derivatives are
\begin{equation}
 K''(0-)=\frac{2\mu^3}{s_0+4D\mu^2},\qquad
 K''(0+)=\frac{\mu}{2D},\qquad
 K''(0+)-K''(0-)=\frac{\mu s_0}{2D(s_0+4D\mu^2)}>0.
\label{eq:extreme2}
\end{equation}
\end{proposition}
\begin{proof}
For positive $\epsilon$, completing the square at the proposed $s$ gives the tilted polynomial $-D y(y-\mu-\epsilon/(2D))^2$. Its two zeros are exactly the stated contacts. The required mean $A/s^2=\mu+O(\epsilon^2)$ lies strictly between them for small positive $\epsilon$, so balance proves optimality and the value formula. On the negative side let $y=A/s^2$. At $(s,\epsilon)=(s_0,0)$ the derivative with respect to $s$ of the stationarity equation is $1+4D\mu^2/s_0>0$. The analytic implicit function theorem gives a local solution with derivative $s'(0)=-\mu/(1+4D\mu^2/s_0)<0$. Hence $s>s_0$ for small negative $\epsilon$. The tilted polynomial then has value $\mu(s-s_0)>0$ at $\mu$, whereas its value at zero is zero. Coercivity and the base strict gap outside neighborhoods of $0$ and $\mu$ confine its maximizers to these neighborhoods. Near zero its derivative stays strictly negative; near $\mu$ its second derivative stays strictly negative. Thus the stationary point $A/s^2$ is the unique global maximizer, and balance again proves optimality. The value derivative on the negative side is $H(A/s^2)$ by the moment formula, and its derivative at zero is $\mu(-2\mu s'(0)/s_0)$. On the positive side direct differentiation of the exact value formula gives the second derivative in \eqref{eq:extreme2}. Both first derivatives tend to zero. The branches are analytic up to zero, establishing the stated regularity without differentiating an uncontrolled remainder.
\end{proof}
\begin{remark}
For the five-mode D example of Remark~\ref{rem:extreme}, the left and right second derivatives are $24565/9143296$ and $85/1024$, with difference $11475/142864$. The first derivative of the value alone cannot detect the allocation corner, but the second derivative does in this particular direction. This is a statement about the rescaled coefficient, not about finite-budget derivatives or all perturbation paths.
\end{remark}

\begin{remark}[Same contact polygon, different allocation response]\label{rem:samepoly}
For any even $m\ge2$ take $r=m+3$, $A=F$, $s=4$, $\mu=A/16$ and $Q=-D y(y-\mu)^m(y-4\mu)^2-4y$. Then $Y=\{0,\mu,4\mu\}$. With $u=y/\mu$, use $H_d=\mu[u(4-u)/3+d u(u-1)(u-4)]$. All have heights $(0,\mu,0)$ and $J_H=[-1,1/3]$, but $H_d'(\mu)=2/3-3d$. If $E=1-2\mu Q''(\mu)/s$, choosing $d=(2/3+Eb)/3$ yields $a(H_d)=\operatorname{proj}_{[-1,1/3]}b$. For example $b=-2,-1/2,0,1$ give four distinct responses. The signed left response is zero (horizontal upper polygon for $-H_d$); the left and right value derivatives are $0,\mu$ regardless of $d$. The finite contact heights therefore do not determine the allocation response at a corner.
\end{remark}

\begin{remark}[Exact switching along a polynomial path]\label{rem:switch}
In the D triple-contact example with $r=5$, $D=128/105$, $A=24/5$, use
\[
 Q_0=-D y(y-1)^2(y-4)^2-4y,\qquad
 H(y)=-y(2y^3-15y^2+24y-20)/9.
\]
The values of $H$ at $0,1,4$ are $0,1,16$. For $0<\epsilon\le1/4$ the exact limiting solution is $s=4-4\epsilon$, with active set $\{0,4\}$. Indeed $H-4y=-y(y-4)^2(2y+1)/9$, and the tilted polynomial equals $-y(y-4)^2[D(y-1)^2+\epsilon(2y+1)/9]$. For $-1/4\le\epsilon<0$, writing $e=-\epsilon$, the exact solution is $s=4-\epsilon$, with active set $\{0,1\}$: use $H-y=-y(y-1)^2(2y-11)/9$ and the strictly positive bracket
\[
 D(y-4)^2-e(2y-11)/9
 =D\left(y-4-\frac{e}{9D}\right)^2+e/3-e^2/(81D)>0.
\]
The balance $\mu=A/s^2$ lies strictly between the two stated contacts in each range, so Theorem~\ref{thm:dual} proves exact optimality. The common tilted maximum is zero. Therefore $K=A/s$ and $x=1/(vs)$ on both intervals. At $\epsilon=0$, $x'_-=1/(16v)$ and $x'_+=1/(4v)$, while $K'_-=3/10$ and $K'_+=6/5$. The allocation is continuous and has a nonzero slope jump. The path is admissible in the harmonic scaling by Lemma~\ref{lem:embed}; exact ties and slopes are statements about the limiting problem, not finite repetitions.
\end{remark}

\section{Special limits and robustness}
At $r=2$ the critical family has $F=15/8$, $D=1$, $C=9/4$. For the phase parameter $\cos(2\phi)=-b/8$ one has $U=2-b/8+(b-1)z-bz^2$. With $b-1=\kappa_B\delta^2$, the limiting maximization in \eqref{eq:L} is $(\kappa+1/(vx))_+^2/4$. The minimizer is in the positive region, solves $(9/2)x^3-\kappa x-1/v=0$, and is unique by strict convexity. The widths are $B^{-2/3}$ in G and $B^{-1/3}$ in D. If instead a small fixed negative perturbation $-\eta z^q$ is added for $1\le q<r$, all other prescribed lower coefficients zero, Lemma~\ref{lem:embed} yields $U=F_d-\eta z^q-D_dz^r$. For $q\ge2$ the proof of Theorem~\ref{thm:cross} applies with $q$ replacing $r$, $Q=-\eta y^q$ and fixed coefficients: the additional highest-degree term is nonpositive, improves localization and vanishes on compact rescaled intervals. Thus the exponents drop to $1-1/(2q-1)$ and $1-1/(4q-2)$. For $q=1$ a constant low count in G, or a count of order $\sqrt B$ in D, makes the low coefficient smaller than $\eta/2$ in the upper construction. Its maximum occurs at zero for large $B$ and the excess over the baseline is $O(t^2)$. The lower bound at zero then forces every optimum to have $n=O(Bt)$. These are upper bounds in the quadratic case, not a classification of arbitrary fixed perturbations.

For finite windows there is also a simple uniform stability estimate. For arbitrary positive weights $w_j$, let $W=\sum w_j$. With changes $\Delta\phi_j,\Delta\omega_j$, the Euclidean chord bound for the readout is
\[
 \|b(\tau)-b'(\tau)\|^2\le\sum_jw_j(|\Delta\phi_j|+T|\Delta\omega_j|)^2,\quad 0\le\tau\le T.
\]
The square roots of G risk, D risk and omitted mass are 1-Lipschitz in the readout (a contraction norm in G, the support function of the zero-data feasible set in D, and a projection norm for omitted mass). They are bounded by $\sqrt W$. Squaring, maximizing and minimizing give the uniform risk difference bound $E_T=2\sqrt W[\sum_jw_j(|\Delta\phi_j|+T|\Delta\omega_j|)^2]^{1/2}$. If the reference window covers a period and $E_{T_B}=o(t\delta)$, its near-optimum localization transfers to the perturbed finite-window optima. This is a sufficient scale, not a sharp frequency-detuning law.

Under the companion support-gap assumption, the exact resonance global floor is $F$. Arbitrarily small detunings to rationally independent frequencies instead give the full phase torus in the infinite window. With $N=2r-1$ and budget $N$, the best floor is $r$ (at most $r-1$ full pairs can be observed and every remaining mode can contribute one). The jump $r-F=(r-1)/(4r)$ and the finite-window stability bound imply that the zero-detuning and infinite-window limits need not commute. No quantitative recurrence-time claim follows.

\section{Evidence and scope}
Sections~\ref{sec:physical}--\ref{sec:endpoint} integrate internal E18--E21 proofs. Section~\ref{sec:multivar} integrates the E22 moment theorem, E23 stability and E24 complete directional-response theorem, and adds the E25 joint differentiability classification. The probability moment characterization uses elementary convex calculus; its application to the optimized harmonic crossover and the exact dimension/derivative gap are the contribution candidates. The accompanying archive records source hashes, a fresh E24 replay and new finite exact-rational checks of the joint differentiability classification, including certified brackets in selected limiting problems. The quantitative refinement in Section~\ref{sec:quant} integrates E26 after internal review and proves a sharper integer count expansion in the three-mode Gaussian case (E27). The new finite audit checks exact rational three-mode relaxed/feasible enclosures and the two-term count and value expansions at selected parameters; it does not certify finite-budget deterministic optima or universal error constants. The E28 internal adversarial review retains these results and adds Proposition~\ref{prop:extreme2}, including exact rational tests of the two branches. The new checks concern the limiting problem. Earlier source proofs remain archived. These tests are not a proof assistant or an independent external review. The prior support-gap proof is inherited only for the global-selection corollaries. The fixed-support crossover, degree and regularity statements have proofs in this text. We do not claim exhaustive classification of all phase perturbations, derivative convergence as $B\to\infty$, uniformity as $r\to\infty$, priority over all Maxwell-set or convex-analytic literature, or physical experimental validation. The companion manuscript is publicly listed as Hexagon preprint 2612.01589v1 (13 December 2026), and its public source includes the cited support-gap theorem. Its local submission source is unchanged. Publication is not independent verification.

\noindent\textbf{AI-use disclosure.} ChatGPT was used extensively to develop, check and draft the mathematical arguments and the reproduction code. This manuscript is primarily AI-generated. The contributor must declare the actual extent of human checking and understanding and confirm approval before deposit; these declarations belong to the deposit metadata.

\end{document}